\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{titling}
\pretitle{\centering\LARGE}\posttitle{\par\vskip .6em}
\preauthor{\par\centering\large}\postauthor{\par}
\predate{}\postdate{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[numbers]{natbib}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\hypersetup{
  bookmarksnumbered=true,
  bookmarksopen=true,
  bookmarksopenlevel=1,
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black,
  pdftitle={Almost-QMA = QAM},
  pdfauthor={Chenghua Liu},
  pdfsubject={Quantum query complexity, random oracles, and public-coin proofs}
}

\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\ifdefined\pdfglyphtounicode
  \newcommand{\delimitermapping}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \delimitermapping{parenleft}{0028}\delimitermapping{parenright}{0029}
  \delimitermapping{bracketleft}{005B}\delimitermapping{bracketright}{005D}
  \delimitermapping{braceleft}{007B}\delimitermapping{braceright}{007D}
  \delimitermapping{floorleft}{230A}\delimitermapping{floorright}{230B}
  \delimitermapping{ceilingleft}{2308}\delimitermapping{ceilingright}{2309}
  \delimitermapping{angbracketleft}{27E8}\delimitermapping{angbracketright}{27E9}
\fi

\makeatletter
\newcommand{\resultmark}[1]{%
  \def\resulttitle{#1 \thetheorem\ifx\@currentlabelname\@empty\else.\space\@currentlabelname\fi}%
  \ifnum\value{subsection}=0
    \bookmark[level=2,dest=\@currentHref]{\resulttitle}%
  \else
    \bookmark[level=3,dest=\@currentHref]{\resulttitle}%
  \fi}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\cube}{\{-1,1\}^N}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\Maj}{\operatorname{Maj}}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\QCMA}{\mathsf{QCMA}}
\newcommand{\QAM}{\mathsf{QAM}}
\newcommand{\QIP}{\mathsf{QIP}}
\newcommand{\cqQAM}{\mathsf{cq\text{-}QAM}}
\newcommand{\qqQAM}{\mathsf{qq\text{-}QAM}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\Pclass}{\mathsf{P}}
\newcommand{\AM}{\mathsf{AM}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\Ac}[1]{\mathsf{Almost}(#1)}
\newcommand{\bqpadv}{\BQP/\mathsf{qpoly}}
\newcommand{\qmaadv}{\QMA/\mathsf{poly}}
\newcommand{\Pub}[1]{\mathsf{Pub}(#1)}
\newcommand{\Class}{\mathcal C}
\newcommand{\hs}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Av}{\mathcal M}
\newcommand{\R}{\mathcal R}
\newcommand{\lo}[1]{\mathcal P_{\le #1}}
\newcommand{\hi}[1]{\mathcal P_{>#1}}
\newcommand{\yes}{\mathrm{yes}}
\newcommand{\no}{\mathrm{no}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title{Almost-QMA $=$ QAM}
\author{Chenghua Liu\\[3pt]
  {\normalsize Institute of Software, Chinese Academy of Sciences, Beijing, China}\\[1pt]
  {\small\href{mailto:liuch.russell@gmail.com}{\texttt{liuch.russell@gmail.com}}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Nisan and Wigderson proved that a language belongs to $\NP$ relative to
almost every oracle if and only if it belongs to $\AM$. We prove the
quantum analogue, $\Ac{\QMA}=\QAM$, answering a question of Marriott and
Watrous. We also prove that $\Ac{\qmaadv}=\qmaadv$ and
$\Ac{\bqpadv}=\bqpadv$.

For a verifier making $T$ queries to an oracle table and receiving a
$w$-qubit proof, we show that $\poly(T,w,1/\eps)$-wise uniformity
preserves the expected maximum acceptance probability to within $\eps$,
regardless of the table length.

The key step is a switching lemma that proves the $\QMA$ random
restriction conjecture of Aaronson, Ingram, and Kretschmer. Consider a
constant-gap verifier making $\polylog(N)$ queries to $N$ bits. A random
restriction leaving each bit free with probability $1/\polylog(N)$
yields, with high probability, a depth-$O(\log N)$ decision tree correct
on all remaining promised inputs. This holds for proofs of arbitrary
length. Each accepting leaf admits a single proof whose acceptance
probability exceeds the soundness threshold by a constant on every
input reaching that leaf.
\end{abstract}

\section{Introduction}\label{sec:intro}

A random oracle supplies independent fair bits indexed by finite binary
strings. Once sampled, it is shared by all inputs. For a complexity
class $\Class$, let $\Ac{\Class}$ consist of the promise problems $\Pi$
such that $\Pi\in\Class^O$ with probability one over the choice of the
oracle $O$.

For languages, Bennett and Gill~\cite{BG} proved that
$\Ac{\Pclass}=\BPP$, and Nisan and Wigderson~\cite{NW} proved that
$\Ac{\NP}=\AM$. The latter equality relates two different uses of
randomness. An oracle machine can address exponentially many random
bits shared by all inputs. In an $\AM$ protocol, Arthur sends Merlin
only polynomially many fresh random bits. Marriott and
Watrous~\cite[Section~6]{MW} asked whether the same equivalence holds
for quantum proofs.

\begin{theorem}\label{th:main}\resultmark{Theorem}
$\Ac{\QMA}=\QAM$, for languages as well as for promise problems.
Moreover, every promise problem $\Pi$ with $\Pr_O[\Pi\in\QMA^O]>0$
belongs to $\QAM$. Both statements relativize.
\end{theorem}

The promise problem is fixed before we sample the oracle, which the
$\QMA^O$ verifier may query in superposition. In $\QAM$~\cite{MW},
Arthur sends a uniformly random string and verifies Merlin's quantum
reply in polynomial time. After amplification, a verifier can read
Arthur's coins from the oracle. Conversely, how can Arthur replace
the oracle table by a short public message?

\subsection{Bounded independence for quantum proofs}\label{sec:overview}

Fix an input and write $x\in\cube$ for the accessible oracle bits.
The verifier accepts a proof $\rho$ with probability $\Tr(A(x)\rho)$,
where $A(x)$ is its acceptance operator. Since Merlin can choose $\rho$
after seeing $x$, we need to estimate
\begin{equation}\label{eq:value}
  \E_x\max_\rho\Tr(A(x)\rho)=\E_x\lmax(A(x)).
\end{equation}
Suppose a distribution with a short seed preserves this expectation.
If Arthur can answer queries to the resulting table efficiently, he can
send the seed as his public message. How much independence among the
table entries suffices? For a verifier making $T$ queries, the entries of
$A(x)$ are polynomials of degree at most $2T$ in $x$~\cite{BBCMW}, so
$2T$-wise uniformity preserves $\E_x A(x)$ exactly. The difficulty is to
preserve the expected \emph{largest eigenvalue}.

\begin{theorem}\label{th:bi}\resultmark{Theorem}
Let $A(x)$ be the acceptance operator of a verifier that makes $T$
queries to $x\in\cube$ and receives a $w$-qubit proof, and let $\eps>0$.
There is $t=\poly(T,w,1/\eps)$, independent of $N$, such that
\[
  \abs[\big]{\E_{x\sim P}\lmax(A(x))-\E_{x\sim U}\lmax(A(x))}\le\eps
\]
for every $t$-wise uniform distribution $P$ on $\cube$, where $U$ is the
uniform distribution.
\end{theorem}

The dependence on $w$ is necessary. For sufficiently large even $N$,
choose a binary linear code $C$ of rate $1/2$ whose dual has minimum
distance $d^\perp\ge\delta N$. Here $\delta>0$ is a constant small
enough that Hamming balls of radius $\delta N$ contain at most $2^{N/3}$
points. A random subspace of dimension $N/2$ has the required dual
distance with high probability by a union bound over nonzero words of
weight below $\delta N$. Identify bits with signs. The verifier measures an
$N$-qubit proof in the computational basis, rejects unless the outcome
$c$ lies in $C$, and otherwise accepts if and only if $c_i=x_i$ for a
uniformly random coordinate $i$. Its maximum acceptance probability is
$1-d_H(x,C)/N$. A uniform codeword is $(d^\perp-1)$-wise uniform,
since any failure of surjectivity on fewer than $d^\perp$ coordinates
would give a nonzero dual word supported there. The optimal acceptance
probability on a codeword is one. For a uniform table, $d_H(x,C)\ge\delta N$
except with probability at most $2^{N/2}\cdot2^{N/3}\cdot2^{-N}=2^{-N/6}$. Since $T=1$
and $w=N$, preserving~\eqref{eq:value} to within $\delta/2$ requires
$t\ge d^\perp\ge\delta w$.

Theorem~\ref{th:games} strengthens Theorem~\ref{th:bi} in two ways.
It allows a constant number of classical moves before the quantum
proof, with each move maximizing or minimizing the value of the
remaining game. It also bounds tail probabilities, which lets us
handle advice. A single advice string or state must work for all
promised inputs of a given length. Even if the probability that such
advice exists is only $2^{-\poly(n)}$, the tail bound guarantees a
short seed that works for the entire length. This yields
$\Ac{\qmaadv}=\qmaadv$ and $\Ac{\bqpadv}=\bqpadv$
(Corollary~\ref{cor:advice}).

\subsection{Random restrictions for QMA}\label{sec:restrictions-intro}

Consider a $\QMA$ verifier making $\polylog(N)$ queries to $N$ bits,
with completeness and soundness thresholds $a$ and $b$ separated by a
constant gap $\Delta=a-b>0$. Leave each coordinate free independently
with probability $p$ and fix the others to independent uniform signs.
Aaronson, Ingram, and Kretschmer~\cite[Theorem~65]{AIK} showed that for
some $p=1/(\sqrt N\,\polylog(N))$ a DNF of polylogarithmic width
approximates the restricted function with small expected error. They
conjectured that the function would still simplify at
$p=1/\polylog(N)$ and asked whether one could retain their guarantee
for proofs of arbitrary length~\cite[Section~6.3]{AIK}.

Theorem~\ref{th:switch} proves this conjecture. The expected number
of free coordinates increases from $\sqrt N/\polylog(N)$ to
$N/\polylog(N)$. With high probability over the restriction, a single
deterministic decision tree of depth $O(\log N)$ correctly classifies
\emph{all} remaining inputs whose maximum acceptance probability is at
least $a$ or at most $b$. The bound is independent of the proof length.

Even when the optimal proof varies with $x$, each accepting leaf $L$
carries a single pure state $\rho_L$ satisfying
$\Tr(A(x)\rho_L)>b+\Delta/3$ for every $x\in L$. We use these common
proofs to construct sandwiching polynomials.

\subsection{Overview of the proof}\label{sec:techniques}

We follow the classical paradigm of random restrictions followed by
polynomial approximation~\cite{Hastad,LMN,Braverman}, but both steps
have to be adapted to the optimization over quantum proofs.

For a fixed input, an $\NP$ oracle machine defines a DNF in the oracle
bits, with one term for each accepting transcript. With high probability, a suitable
random restriction reduces this DNF to a shallow decision tree. For quantum proofs, even a
constant-precision net of $w$-qubit pure states has doubly exponential
size in $w$, making a direct union bound too costly.

Agarwal and Ben-David~\cite{AB} proved a restriction lemma for functions
of low approximate degree. Wang~\cite{Wang} proved a switching lemma
for bounded low-degree polynomials with parameters independent of $N$.
For each fixed proof $\rho$, the acceptance probability $\Tr(A(x)\rho)$
is a bounded polynomial of degree at most $2T$. Maximizing over $\rho$
can raise the degree to $N$ even for $T=1$. A verifier can measure the
proof to obtain an index $i$, query $x_i$, and accept if $x_i=-1$.
Its optimal acceptance probability is $\mathrm{OR}_N(x)
=1-2^{-N}\prod_{i=1}^N(1+x_i)$ in this encoding.

We choose an optimal proof at each input and track the probabilities
with which the verifier queries the individual coordinates. If a restriction fails, we can choose an input witnessing
the failure, but that choice depends on the restriction. Coupling this
input to a uniform one (Lemma~\ref{lem:couple}) lets us control the
query probabilities without a union bound over proofs. For a target
depth $q$, we obtain a restriction density
$p=\Omega(\Delta^2/((T+1)^2q))$ and failure probability at most $2^{-q}$,
both independent of $N$ and $w$.

We next turn the decision trees into sandwiching polynomials. Averaging
the leaf labels over the restriction gives a function with a rapidly
decaying Fourier tail. This yields accurate polynomial approximations
in every fixed $L^c$ norm. Yet a $t$-wise uniform distribution can
concentrate on a set of tiny uniform measure. We therefore need
pointwise control of the error on inputs where the promise forces a
particular answer. We obtain it by combining the states $\rho_L$ with
polynomial spectral filters of $A(x)$ (Lemma~\ref{lem:wrong}). The proof
length enters here because we approximate the entries of matrices of
dimension $2^w$ to accuracy exponentially small in $w$. The resulting
degree is polynomial in $w$.

\subsection{Discussion}\label{sec:discussion}

Kobayashi, Le Gall, and Nishimura~\cite{KLN} write $\cqQAM$ for $\QAM$,
and $\qqQAM$ for the variant in which Arthur's message consists of
halves of EPR pairs. Liu~\cite[Theorem~1.1]{Liu} proved that
$\qqQAM=\QIP(2)=\PSPACE$, so that
\[
  \Ac{\QMA}=\cqQAM\subseteq\qqQAM=\PSPACE.
\]
For languages, equality of $\cqQAM$ and $\qqQAM$ would collapse the
counting hierarchy to its second level~\cite[p.~2]{Liu}. Indeed,
$\QAM\subseteq\mathsf{BP}\cdot\PP$ by Marriott and
Watrous~\cite{MW}, and $\mathsf{BP}\cdot\PP\subseteq\PP^{\PP}$, so
equality would imply $\PSPACE\subseteq\PP^{\PP}$.

The two kinds of challenge already differ for a single verifier.
Suppose Arthur sends the register $R'$ of
$\lvert\Phi_d\rangle=d^{-1/2}\sum_{r=1}^d\lvert r\rangle_R\lvert r\rangle_{R'}$
and measures an effect $\Lambda$ on $R$ and Merlin's reply $B$. Merlin
cannot change the reduced state on $R$, and by Uhlmann's theorem he can
prepare every state with this reduced state, so the value of the
protocol is
\[
  \max\bigl\{\Tr(\Lambda\tau):\tau\succeq0,\ \Tr_B\tau=I_R/d\bigr\}.
\]
When $\Lambda=\sum_r\lvert r\rangle\langle r\rvert\otimes A_r$,
the value is $d^{-1}\sum_r\lmax(A_r)$, as in~\eqref{eq:value}. For the
projector $\Lambda=\lvert\Phi_d\rangle\langle\Phi_d\rvert$ the value is
one, whereas any feasible state classical on $R$ gives value at most~$1/d$.

With one existential classical move and no quantum proof ($w=0$), the
same argument gives $\Ac{\QCMA}=\mathsf{cc\text{-}QAM}$ in the notation
of~\cite{KLN}. Arthur sends a uniformly random string, Merlin replies with
a classical string, and Arthur verifies in quantum polynomial time.

Several questions remain open. What is the optimal dependence of $t$
on $T,w$, and $1/\eps$ in Theorem~\ref{th:bi}? The code example gives
$t=\Omega(w)$ for constant error. Can one also bound the Fourier
$\ell_1$ norms of the sandwiching polynomials? Such bounds would let us
control the error in~\eqref{eq:value} under small-bias distributions.

Finally, the switching argument uses only a choice of an optimal proof
at each input. The spectral filters in Section~\ref{sec:sandwich} use the
stronger fact that the optimum is the largest eigenvalue of the
acceptance operator. For $\QMA(2)$, where the maximum is over product
states, we do not know whether public coins can replace a random oracle.

\section{Preliminaries}\label{sec:prelim}

\subsection{Functions on the cube}

We write $[N]=\{1,\ldots,N\}$ and $U$ for the uniform distribution on
$\cube$. For a function $f$ on the cube and $c\ge1$ let
$\norm{f}_c=(\E_U\abs{f}^c)^{1/c}$. We identify each function on the
cube with its unique multilinear representation, reducing polynomials
modulo the relations $x_i^2=1$. For $J\subseteq[N]$ let
$\chi_J(x)=\prod_{i\in J}x_i$, let $\lo l$ be the orthogonal projection
onto the span of the characters $\chi_J$ with $\abs{J}\le l$, and let
$\hi l=I-\lo l$. A distribution on $\cube$ is \emph{$t$-wise uniform} if
its marginal on every set of at most $t$ coordinates is uniform. Such a
distribution assigns the same expectation as $U$ to every polynomial of
degree at most $t$. A \emph{sum of squares of order $t$} is a sum of
squares of real polynomials of degree at most $t$.

For matrices, $\preceq$ is the L\"owner order, $\norm{\cdot}_\op$ is the
operator norm, and $\norm{B}_\hs=(\Tr B^*B)^{1/2}$. For a matrix-valued
function $G$ on the cube we put
$\norm{G}_{c,\hs}=(\E_U\norm{G(x)}_\hs^c)^{1/c}$. We write
$\poly_H(\cdots)$ for a quantity bounded by a polynomial in the indicated
arguments whose degree and coefficients depend only on $H$. We use $\log$ for base two and $\ln$ for base $e$.

\subsection{Restrictions and decision trees}

A \emph{restriction} is a map $\xi:[N]\to\{-1,1,*\}$. Its \emph{free
set} is $S=\xi^{-1}(*)$, and its \emph{face} $[\xi]\subseteq\cube$ is the
set of words that agree with $\xi$ outside $S$. For $0<p\le1$ let
$\R_p$ be the distribution of restrictions in which each coordinate is
free independently with probability $p$ and is otherwise fixed to a
uniformly random sign. If the free coordinates of $\xi\sim\R_p$ are
restricted further by an independent restriction drawn from $\R_s$, the
result is distributed according to $\R_{ps}$. A decision tree on a face
queries free coordinates adaptively. We identify each leaf $L$ with the
set of inputs that reach it. The depth of a tree is the maximum number
of queries along a path from the root to a leaf. A function that is
constant on the leaves of a tree of depth $d$ is a polynomial of degree
at most $d$ in the free coordinates.

\subsection{Verifiers and games}

A \emph{verifier} with $T$ queries and $w$ proof qubits receives a
$w$-qubit proof, applies $T+1$ channels that do not depend on $x$,
interleaved with $T$ applications of the oracle
$\lvert i,s\rangle\mapsto\lvert i,s\oplus\tfrac12(1-x_i)\rangle$, and
finally measures a two-outcome observable. Its \emph{acceptance operator}
is the effect $0\preceq A(x)\preceq I$ on the proof register for which
$\Tr(A(x)\rho)$ is the probability of accepting $\rho$. The entries of
$A(x)$ are polynomials of degree at most $2T$ in
$x$~\cite{BBCMW}.

\begin{definition}\label{def:game}\resultmark{Definition}
A \emph{game of height $H$} is a finite rooted tree in which every path
from the root to a leaf contains at most $H$ internal nodes. Each
internal node is labelled $\max$ or $\min$. Each leaf $v$ carries a
verifier, with acceptance operator $A_v(x)$, and is either plain or
complemented. The value $V_v(x)$ of a leaf is $\lmax(A_v(x))$ if it is
plain and $1-\lmax(A_v(x))$ if it is complemented. The value of an
internal node is the maximum or the minimum of the values of its
children. The value $V(x)$ of the game is the value of the root.
\end{definition}

A single verifier is a game of height zero. We shall always write $M$
for the number of nodes of a game, and assume that every verifier in it
makes at most $T$ queries and receives at most $w$ qubits.

We shall use polynomials to separate the spectrum of an acceptance
operator around a threshold.

\begin{lemma}[Spectral filters]\label{lem:filter}\resultmark{Lemma}
Let $0\le\theta_0<\theta_1\le1$ and $0<\nu\le1/2$. There is a real
polynomial $B$ of degree $O((\theta_1-\theta_0)^{-2}\log(1/\nu))$ such
that $0\le B\le1$ on $[0,1]$, $B\le\nu$ on $[0,\theta_0]$, and
$B\ge1-\nu$ on $[\theta_1,1]$. Consequently, if $A(x)$ is the acceptance
operator of a verifier with $T$ queries, then $0\preceq B(A(x))\preceq
I$, the entries of $B(A(x))$ are polynomials of degree at most
$2T\deg B$, and $\norm{B(A(x))}_\op$ is at most $\nu$ if
$\lmax(A(x))\le\theta_0$ and at least $1-\nu$ if
$\lmax(A(x))\ge\theta_1$.
\end{lemma}

\begin{proof}
Let $B(s)$ be the probability that the average of $n$ independent
Bernoulli variables with mean $s$ is at least $(\theta_0+\theta_1)/2$.
This is a polynomial of degree $n$ in $s$ with values in $[0,1]$, and
Hoeffding's inequality gives the remaining properties for
$n=O((\theta_1-\theta_0)^{-2}\log(1/\nu))$.
\end{proof}

\subsection{Complexity classes}

For complexity classes we use uniform polynomial-time verifiers over a
fixed finite gate set, with coherent access to any oracle.
For a fixed word $\omega$ over the alphabet $\{\exists,\forall\}$, let
$\Class_\omega$ be the class defined like $\QMA$, except that the quantum
proof is preceded by classical moves as prescribed by $\omega$. Each move
is a string of polynomial length chosen after seeing the previous ones.
Starting with the optimal acceptance probability of the final $\QMA$
verifier, we evaluate the moves from last to first, maximizing at
existential moves and minimizing at universal moves. For instance, on
input $y$ with $\omega=\exists\forall$ the value is
$\max_{y_1}\min_{y_2}\lmax(A_{y,y_1,y_2})$. The value must be at least
$2/3$ on yes-instances and at most $1/3$ on no-instances. In
$\Pub{\Class_\omega}$, Arthur first sends a uniformly random string of
polynomial length, and the value is averaged over this string. For the
empty word, $\Class_\omega=\QMA$ and $\Pub{\Class_\omega}=\QAM$. On a fixed
input, the value of a verifier in $\Class_\omega$ is the value of a game of
height $\abs{\omega}$ in the sense of Definition~\ref{def:game}, with
$\log M$ polynomial in the input length.

Amplification is by parallel repetition with a majority vote. Let
$\Maj_m(p_1,\ldots,p_m)$ be the probability that more than $m/2$ of $m$
independent Bernoulli variables with means $p_1,\ldots,p_m$ equal one.

\begin{lemma}\label{lem:majority}\resultmark{Lemma}
Let $\mathcal V_1,\ldots,\mathcal V_m$ be verifiers in $\Class_\omega$ with
values $p_1,\ldots,p_m$ on a given input. The verifier that runs them in
parallel, receiving at each move one string for each copy, and accepts
if a majority of the copies accept, has value $\Maj_m(p_1,\ldots,p_m)$.
\end{lemma}

\begin{proof}
Fix all classical moves. In a product of eigenbases of the acceptance
operators of the copies, the acceptance operator of the majority vote is
diagonal, and its diagonal entries are the values of $\Maj_m$ at the
corresponding tuples of eigenvalues. By monotonicity of $\Maj_m$, a
product of top eigenvectors attains the largest eigenvalue of the
majority operator, even if Merlin may send an entangled proof. Working
backwards through the classical moves, the legal moves of each player
form a product over the copies, so the optimal moves can be chosen
coordinatewise, and monotonicity again gives the claim.
\end{proof}

If the public strings of the copies are independent, averaging over them
gives $\Maj_m$ evaluated at the average values, since $\Maj_m$ is
multilinear. This extends the amplification argument of Marriott and
Watrous for $\QAM$~\cite{MW}.

\section{A switching lemma with common proofs}\label{sec:faces}

Throughout this section, $A(x)$ is the acceptance operator of a single
verifier with $T$ queries and $w$ proof qubits, and
$\lambda(x)=\lmax(A(x))$. We fix thresholds $0\le b<a\le1$, write
$\Delta=a-b$, and put
\[
  F=\max\{1,144T^2/\Delta^2\}.
\]

\begin{theorem}\label{th:switch}\resultmark{Theorem}
Let $q\ge1$ be an integer and $0<p\le1/(4096Fq)$. With probability at
least $1-2^{-q}$ over $\xi\sim\R_p$, there is a decision tree of depth
less than $q$ on $[\xi]$, each of whose leaves $L$ is either rejecting,
in which case $\lambda<a-\Delta/3$ on $L$, or accepting, in which case
there is a pure state $\rho_L$ with $\Tr(A(x)\rho_L)>b+\Delta/3$ for all
$x\in L$.
\end{theorem}

Thus every input with $\lambda(x)\ge a$ reaches an accepting leaf and
every input with $\lambda(x)\le b+\Delta/3$ reaches a rejecting leaf.
For the parameters of Section~\ref{sec:restrictions-intro}, take
$q=\lceil c\log N\rceil$ for fixed $c>0$ and $N\ge2$, and set
$p=1/(4096Fq)$. When $T=\polylog(N)$ and $\Delta$ is constant, this
gives $p=1/\polylog(N)$, depth $O(\log N)$, and failure probability at
most $N^{-c}$ for every proof length $w$. The proof uses the fact that the
fixed bits are uniform. In the lemmas below $q$ is a positive integer.

\subsection{Query weights}

For each $x$ fix a top eigenvector of $A(x)$, and let $\rho_x$ be the
corresponding pure state, so that $\Tr(A(x)\rho_x)=\lambda(x)$. Let
$p_{j,i}(x)$ be the probability of finding address $i$ in the query
register immediately before the $j$-th query, in the computation on $x$
with proof $\rho_x$. For $x,y\in\cube$ let $D(x,y)=\{i:x_i\ne y_i\}$. The
hybrid argument of Bennett, Bernstein, Brassard, and
Vazirani~\cite{BBBV} gives
\begin{equation}\label{eq:hybrid}
  \abs{\Tr(A(x)\rho_x)-\Tr(A(y)\rho_x)}
  \le2\sum_{j=1}^T\sqrt{\sum_{i\in D(x,y)}p_{j,i}(x)}
  \le2\sqrt{T\sum_{j=1}^T\sum_{i\in D(x,y)}p_{j,i}(x)}.
\end{equation}
To see the first inequality, purify the computation and compare the
hybrids that use $x$ for the first $j-1$ and $j$ queries, respectively,
and $y$ thereafter. Their states agree immediately before query $j$.
The two oracle operators agree outside $D(x,y)$ and differ in operator
norm by at most two. The distance between the states just after the
query is therefore at most $2\sqrt{\sum_{i\in D(x,y)}p_{j,i}(x)}$.
The remaining isometries preserve this distance, which bounds the
change in acceptance probability. Summing over $j$ gives the first
inequality, and Cauchy--Schwarz gives the second.

Define the weights
\[
  c_i(x)=\frac{144T}{\Delta^2}\sum_{j=1}^Tp_{j,i}(x).
\]
Their sum is at most $F$, and~\eqref{eq:hybrid} shows that for all $x$
and $y$,
\begin{equation}\label{eq:row}
  \sum_{i\in D(x,y)}c_i(x)<1
  \quad\text{implies}\quad
  \Tr(A(y)\rho_x)>\lambda(x)-\Delta/6.
\end{equation}
A random set that contains each coordinate independently with
probability $r$ therefore has expected weight at most $rF$ at any fixed
$x$. To exploit this on a random face we must control the weights at an
input that depends on the face. This is achieved by the following
coupling, which retains the bits of such an input on the free
coordinates.

\begin{lemma}\label{lem:couple}\resultmark{Lemma}
Let $0<r\le1/2$, let $\xi\sim\R_r$ have free set $S$, and let
$X(\xi)\in[\xi]$ be chosen arbitrarily for each $\xi$. There is a
coupling of $\xi$ with a random set $W\subseteq[N]$, containing each
coordinate independently with probability $2r$, and a uniformly random
$Y\in\cube$ independent of $W$, such that $S\subseteq W$,
$D(X,Y)\subseteq W\setminus S$, and $\Pr[i\in W\mid\xi]=r/(1-r)$ for
every $i\notin S$.
\end{lemma}

\begin{proof}
Sample $W$ and an independent uniformly random $Z\in\cube$. Let $S$ be a
uniformly random subset of $W$, and let $\xi$ leave the coordinates in
$S$ free and fix every other coordinate $i$ to $Z_i$. Then $\xi$ is
distributed according to $\R_r$, and by independence of the coordinates
$\Pr[i\in W\mid\xi]=\Pr[i\in W\mid i\notin S]=r/(1-r)$ for $i\notin S$.

Fix $W$ and $Z$. For each $B\subseteq W$, take the restriction with free
set $B$ and fixed signs from $Z$. The choice of $X$ prescribes a sign on
each coordinate of $B$. We claim that the subsets of $W$ can be matched
bijectively to the words in $\{-1,1\}^W$ so that each subset receives a
word extending its prescription. This holds for $W=\emptyset$.
Otherwise pick $i\in W$, and for each
$B\subseteq W\setminus\{i\}$ assign to $B\cup\{i\}$ its prescribed bit at
$i$ and to $B$ the opposite bit. In each of the two resulting classes,
every subset of $W\setminus\{i\}$ occurs exactly once after removing
$i$, and the claim follows by induction on $\abs{W}$.

Let $Y_W$ be the word assigned to $S$ and let $Y_{[N]\setminus W}=
Z_{[N]\setminus W}$. Conditionally on $W$ and $Z$ the set $S$ is
uniformly random, so $Y_W$ is uniformly random, and hence $Y$ is
uniformly random and independent of $W$. By construction $Y$ agrees with
$X$ on $S$, and both agree with $Z$ outside $W$.
\end{proof}

\subsection{Certifying conjunctions}

A \emph{conjunction} on a face $[\xi]$ prescribes the values of some of
the free coordinates of $\xi$, and its \emph{width} is the number of
prescribed coordinates. A conjunction \emph{certifies} a pure state
$\rho$ if $\Tr(A(z)\rho)>b+\Delta/3$ for every $z\in[\xi]$ that satisfies
it.

\begin{lemma}\label{lem:terms}\resultmark{Lemma}
Let $r=1/(32F)$. With probability at least $1-2\cdot8^{-q}$ over
$\xi\sim\R_r$, every $X\in[\xi]$ with $\lambda(X)\ge a-\Delta/3$
satisfies a conjunction of width less than $q$ that certifies some pure
state.
\end{lemma}

\begin{proof}
Call $\xi$ \emph{bad} if the conclusion fails. For bad $\xi$ choose
$X\in[\xi]$ with $\lambda(X)\ge a-\Delta/3$ that satisfies no
conjunction of width less than $q$ certifying a pure state. On other
faces choose $X\in[\xi]$ arbitrarily. In the coupling of
Lemma~\ref{lem:couple}, conditional on $\xi$, the expected weight of
$W\setminus S$ at $X$ is at most $rF/(1-r)<1/2$. Thus with conditional
probability at least $1/2$ this weight is less than one. Call this
event \emph{favorable}. If $\xi$ is bad and the outcome is favorable,
then by~\eqref{eq:row} every $y$ differing from $X$ only on
$W\setminus S$ satisfies
$\lambda(y)\ge\Tr(A(y)\rho_X)>\lambda(X)-\Delta/6\ge b+\Delta/2$.

Consider a randomized procedure that sees only $Y$ and uses fresh
independent coins. Starting at $y=Y$, it attempts $q$ rounds. In each
round it first stops if $\lambda(y)\le b+\Delta/2$. Otherwise it draws
index $i$ with probability $c_i(y)/F$, stopping if no index is drawn or
if $i$ has appeared before. It then replaces $y_i$ by a uniform random
sign. The entire sequence of indices is independent of $W$ because
$Y$ and the coins are independent of $W$. Hence the probability of
completing all $q$ rounds with all $q$ distinct indices in $W$ is at
most $(2r)^q$.

On the other hand, condition on a bad $\xi$ and a favorable outcome, and
suppose that after some rounds all indices chosen so far lie in $W$ and
all new signs agree with $X$. Let $J$ be the set of these indices, so
that $\abs{J}<q$. The current word $y$ differs from $X$ only on
$W\setminus S$, so the procedure passes the threshold test. The conjunction that
prescribes the bits of $X$ on $J\cap S$ is satisfied by $X$ and has
width less than $q$, so it does not certify $\rho_y$. Hence there is
$z\in[\xi]$ that agrees with $X$ on $J\cap S$ and satisfies
$\Tr(A(z)\rho_y)\le b+\Delta/3<\lambda(y)-\Delta/6$. Since $z$ agrees
with $y$ on $J$ and outside $W$, we have $D(y,z)\subseteq W\setminus J$,
and~\eqref{eq:row} shows that the weight of $W\setminus J$ at $y$ is at
least one. The next round therefore chooses a new index in $W$ and the
correct sign with probability at least $1/(2F)$. Consequently the
procedure completes all rounds with all indices in $W$ with probability
at least $\frac12(2F)^{-q}\Pr[\xi\text{ is bad}]$. Comparing the two
bounds gives $\Pr[\xi\text{ is bad}]\le2(4rF)^q=2\cdot8^{-q}$.
\end{proof}

\subsection{Ordered switching}

A second restriction allows a shallow decision tree to find the first
satisfied certifying conjunction together with the state it certifies.

\begin{lemma}\label{lem:ordered}\resultmark{Lemma}
Consider a list of conjunctions of width at most $q$, each carrying a
label, and let $s=1/(128q)$. Except with probability at most
$\frac87\,8^{-q}$ over a restriction drawn from $\R_s$, the label of the
first satisfied conjunction, or a default label if there is none, is
computed by a decision tree of depth less than $q$.
\end{lemma}

\begin{proof}
The canonical decision tree takes the first conjunction in the list that
is not yet falsified, queries its free variables, and outputs its label
if it is satisfied. Otherwise it proceeds to the next conjunction that
is not yet falsified, and it outputs the default label when none is
left. We bound the probability that this tree has depth at least $q$ by
H\aa stad's encoding argument~\cite{Hastad}.

Let $\xi$ be a restriction for which the canonical tree has depth at
least $q$, and fix, in a canonical way, a path with at least $q$
queries. The path consists of blocks, one for each conjunction whose
free variables it queries. Let $j$ be the number of queries in the
shortest initial sequence of blocks that contains at least $q$ queries,
so that $q\le j<2q$. Let $\xi'$ be obtained from $\xi$ by setting each of
these $j$ variables to the value that satisfies its conjunction. For
each of them record its position in its conjunction, its value along the
path, and whether it is the last recorded variable of its conjunction.
There are at most $4q$ possibilities per variable.

From $\xi'$ and the record one recovers $\xi$. Indeed, the conjunctions
preceding the first block are falsified by the fixed part of $\xi$, and
the conjunction of the first block is satisfied by $\xi'$, so it is the
first conjunction satisfied by $\xi'$. The record identifies which of its
variables were free in $\xi$. After resetting these variables to their
values along the path, the same argument identifies the conjunction of
the second block, and so on. Since $\Pr[\xi]/\Pr[\xi']=(2s/(1-s))^j\le
(4s)^j$, the failure probability is at most
$\sum_{j\ge q}(16sq)^j=\frac87\,8^{-q}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:switch}]
Let $r=1/(32F)$ and $s=1/(128q)$, and generate $\xi\sim\R_{rs}$ by first
drawing $\xi_1\sim\R_r$ and then restricting its free coordinates by an
independent $\xi_2\sim\R_s$. On each face $[\xi_1]$ satisfying
the conclusion of Lemma~\ref{lem:terms}, list all conjunctions of width less than $q$ that
certify a pure state. Label each by a state it certifies and use
\emph{reject} as the default label. By Lemmas~\ref{lem:terms}
and~\ref{lem:ordered}, the probability that either stage fails is at
most $(2+\frac87)8^{-q}\le2^{-q}$. On success, a tree of depth less
than $q$ on $[\xi]$ computes the first satisfied label. On a leaf
labelled $\rho$, each input satisfies a conjunction certifying $\rho$,
so $\Tr(A(x)\rho)>b+\Delta/3$ throughout the leaf. On a leaf labelled
\emph{reject}, no listed conjunction is satisfied, so $\lambda<a-\Delta/3$
by Lemma~\ref{lem:terms}. This proves the theorem for $p=rs$. Smaller
values of $p$ are obtained by restricting further, which preserves the
conclusion.
\end{proof}

\subsection{Games}

We now combine the trees at the leaves of a game
(Definition~\ref{def:game}). At a $\max$ node, knowing that some child
accepts is insufficient for the argument in Section~\ref{sec:sandwich}.
We need to name a child that accepts throughout the current leaf.
A $\min$ node has the analogous requirement for rejection. We use the
same thresholds $a,b$ at every node and define $F$ with the common
query bound $T$.

\begin{definition}\label{def:labelling}\resultmark{Definition}
A \emph{certified labelling} of depth $d$ on a face $[\xi]$ assigns to
every node $v$ a decision tree of depth less than $d$ on $[\xi]$ with
leaves labelled $0$ or $1$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $v$ is a plain leaf, then $\lmax(A_v)<a-\Delta/3$ on every
$0$-leaf, and every $1$-leaf $L$ carries a pure state $\rho_L$ with
$\Tr(A_v(x)\rho_L)>b+\Delta/3$ for all $x\in L$. If $v$ is a complemented
leaf, the same holds with $a,b$ replaced by $1-b,1-a$ and the labels
$0,1$ interchanged.
\item If $v$ is a $\max$ node, its tree computes the OR of the labels of
its children, and every $1$-leaf specifies a child that has label $1$
throughout the leaf. If $v$ is a $\min$ node, the same holds with OR
replaced by AND and the labels $0,1$ interchanged.
\end{enumerate}
\end{definition}

We say that the answer at a node $v$ is \emph{forced} to be $1$ at $x$ if
$V_v(x)\ge a$, and \emph{forced} to be $0$ if $V_v(x)\le b$. By induction
on the height, in a certified labelling the label of every node agrees
with its forced answer wherever the answer is forced.

\begin{lemma}\label{lem:labels}\resultmark{Lemma}
Let $q\ge1$ and $p=(4096Fq)^{-1}(128q)^{-H}$. With probability at least
$1-M2^{-q}$ over $\xi\sim\R_p$, the face $[\xi]$ has a certified
labelling of depth $q$.
\end{lemma}

\begin{proof}
Draw a first restriction of density $1/(4096Fq)$ and apply
Theorem~\ref{th:switch} at every leaf of the game, with the thresholds
$1-b,1-a$ at complemented leaves. Then run one round for each height
$1,\ldots,H$, including any unused heights. For a $\max$ node, list
the paths to the $1$-leaves
in the trees of all its children, each labelled by the corresponding
child. These are conjunctions of width less than $q$. Use one fresh
restriction of density $1/(128q)$ per round, shared by all nodes at
that height, and restrict all existing trees accordingly. By
Lemma~\ref{lem:ordered}, we can output $1$ and name the child of the
first satisfied conjunction, with default output $0$. For a $\min$ node
use the paths to $0$-leaves and default output $1$.
Conditional on success in earlier rounds, each node fails with
probability at most $2^{-q}$. The union bound gives $M2^{-q}$, and
the final restriction has distribution $\R_p$.
\end{proof}

\section{Sandwiching polynomials}\label{sec:sandwich}

We now state and prove the general form of Theorem~\ref{th:bi}.

\begin{theorem}\label{th:games}\resultmark{Theorem}
Fix an integer $H\ge0$. Let $V$ be the value of a game of height $H$, let
$0\le b<a\le1$, and let $k\ge1$ be an integer. There is
$t=\poly_H(T+1,w+1,\log(2M),1/(a-b),k)$ such that every two $t$-wise
uniform distributions $P$ and $Q$ on $\cube$ satisfy
\begin{equation}\label{eq:tail}
  \Pr_P[V\ge a]\le\Pr_Q[V>b]+2^{-k}.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:mean}\resultmark{Corollary}
In the setting of Theorem~\ref{th:games}, with $\Delta=a-b$,
\begin{equation}\label{eq:mean}
  \abs{\E_PV-\E_QV}\le\Delta+2^{-k}.
\end{equation}
\end{corollary}

\begin{proof}
For fixed $\Delta$, the same $t$ works for all $a\in[\Delta,1]$ with
$b=a-\Delta$. Integrating~\eqref{eq:tail} over this interval and bounding
the remaining integral over $[0,\Delta]$ by $\Delta$ gives
$\E_P V\le\E_Q V+\Delta+2^{-k}$. Interchanging $P$ and $Q$ proves the claim.
\end{proof}

For $0<\eps<1$, Theorem~\ref{th:bi} follows by taking $H=0$, $Q=U$,
$\Delta=\eps/2$ and $k=\lceil\log(2/\eps)\rceil$. For $\eps\ge1$ it is
immediate. To prove Theorem~\ref{th:games}, we construct sandwiching
polynomials. Let
\[
  Y=\{x:V(x)\ge a\},\qquad Z=\{x:V(x)\le b\}.
\]

\begin{theorem}\label{th:sos}\resultmark{Theorem}
For every integer $k\ge1$ there are real polynomials $f_-,f_+$ and a function
$f:\cube\to[0,1]$ with $f=1$ on $Y$ and $f=0$ on $Z$, such that
$f_-\le f\le f_+$ and $\norm{f_+-f_-}_2\le2^{-k}$. Moreover, $f_+$,
$1-f_-$, and $f_+-f_-$ are sums of squares of order
$t_0=\poly_H(T+1,w+1,\log(2M),1/(a-b),k)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:games}]
Let $t=2t_0$. Since $\one_Y\le f\le\one_{\{V>b\}}$ and polynomials of
degree at most $t$ have the same expectation under $P$, $Q$, and $U$,
\[
  \Pr_P[V\ge a]-\Pr_Q[V>b]\le\E_Pf_+-\E_Qf_-=\E_U(f_+-f_-)
  \le\norm{f_+-f_-}_2\le2^{-k}.\qedhere
\]
\end{proof}

We need the bounds to hold on the entire cube. The inequalities
$f_+\ge1$ on $Y$ and $f_-\le0$ on $Z$ alone would leave the contribution
of the gap $\{b<V<a\}$ uncontrolled.

The construction has three steps. We first approximate averages of
decision-tree labels by low-degree polynomials. We then use the common
proofs to control these approximations pointwise on $Y$ and $Z$.
Finally, we normalize a pair of approximations to ensure that the two
bounds are ordered even inside the gap.

\subsection{Averages over random faces}

Fix a positive integer $q$ to be chosen in Section~\ref{sec:sosproof},
and let $p$ be as in Lemma~\ref{lem:labels}. A pair $(S,x)$, with
$S\subseteq[N]$ and $x\in\cube$, defines the face with free set $S$
and fixed bits $x_{[N]\setminus S}$. Include each coordinate in $S$
independently with probability $p$ and draw $x\sim U$ independently of
$S$. The resulting restriction has law $\R_p$.

Call a face \emph{good} if it admits a certified labelling of depth $q$.
On each good face fix one such labelling, including its leaf states.
On bad faces set all labels to zero. Write $e(S,x)$ for the indicator
of a good face and $z_v(S,x)$ for the label assigned to $x$ by the
tree at node $v$. Lemma~\ref{lem:labels} gives
$\Pr_{S,x}[e(S,x)=0]\le M2^{-q}$.

For a function $g(S,x)$ let
\[
  \Av g(x)=\E_S\,g(S,x),
\]
where $S$ contains each coordinate independently with probability $p$.
We say that $g$ has \emph{degree at most $r$ on faces} if, for all fixed
$S$ and $x_{[N]\setminus S}$, it is a polynomial of degree at most $r$
in $x_S$. For example, $e$ has degree zero on faces, and labels,
indicators of specified children, and entries of the states $\rho_L$
have degree less than $q$ on faces. We set these indicators and matrix
entries to zero wherever no child or state is specified.

\begin{lemma}\label{lem:avg}\resultmark{Lemma}
Let $g$ have degree at most $r$ on faces and satisfy $\abs{g}\le1$, and
let $f=\Av g$. Then $\norm{\hi lf}_2^2\le e^{-pl/8}$ for integers $l\ge2r/p$.
Consequently, for all integers $c\ge2$ and $K\ge1$ there is a polynomial
$P$ of degree $\poly_c(r+1,1/p,K)$ with $\norm{f-P}_c\le2^{-K}$.
\end{lemma}

\begin{proof}
For fixed $S$, the Fourier coefficient $\widehat{g_S}(J)$ of
$g(S,\cdot)$ vanishes unless $\abs{J\cap S}\le r$. Since
$\widehat f(J)=\E_S\widehat{g_S}(J)$, the Cauchy--Schwarz inequality and
Parseval's identity give
\[
  \norm{\hi lf}_2^2
  \le\sum_{\abs J>l}\Pr_S\bigl[\abs{J\cap S}\le r\bigr]\,
     \E_S\abs{\widehat{g_S}(J)}^2
  \le\Pr\bigl[\Bin(l,p)\le r\bigr]
  \le e^{-pl/8},
\]
where the last step is the Chernoff bound, valid since $r\le pl/2$.
Taking $l=\lceil\max\{2r/p,128cK/p\}\rceil$ gives
$\norm{\hi l f}_2\le2^{-8cK}$, so Lemma~\ref{lem:lpraise} proves the
second assertion.
\end{proof}

We also need to approximate polynomials in such averages. Let
$\mathsf M_f$ denote multiplication by $f$.

\begin{lemma}\label{lem:comp}\resultmark{Lemma}
Let $g$ and $f$ be as in Lemma~\ref{lem:avg}, and assume in addition that
$0\le f\le1$. Let $B(s)=\sum_{i=0}^m\beta_is^i$ satisfy $\abs{B}\le1$ on
$[0,1]$. For all integers $c\ge2$ and $K\ge1$ there is a polynomial $P$
of degree $\poly_c(r+1,1/p,K,m,\log(2+\sum_i\abs{\beta_i}))$ with
$\norm{B(f)-P}_c\le2^{-K}$.
\end{lemma}

\begin{proof}
We first bound the effect of multiplying by $f$ on Fourier degrees.
There is an absolute constant $c_0>0$ such that for nonnegative integers $i,j$,
\begin{equation}\label{eq:band}
  \norm{\hi j\mathsf M_f\lo i}_{2\to2}\le2e^{-c_0p(j-i)^2/j}
  \qquad\text{whenever } j>i \text{ and } p(j-i)\ge4r.
\end{equation}
Let $\phi$ be a unit vector of degree at most $i$, let $\phi'$ be a unit
vector in the range of $\hi j$, and write
$\langle\phi',f\phi\rangle=\E_S\langle\phi',g(S,\cdot)\phi\rangle$. For
fixed $S$, split $\phi$ into its components on the characters with
$\abs{J\cap S}>pi+p(j-i)/4$ and with $\abs{J\cap S}\le pi+p(j-i)/4$. The
expected squared norm of the first component is at most
$\Pr[\Bin(i,p)>pi+p(j-i)/4]$. Multiplying the second component by
$g(S,\cdot)$ gives a function of degree at most $p(i+j)/2$ in $x_S$, so
only the component of $\phi'$ on characters with
$\abs{J\cap S}\le p(i+j)/2$ contributes, and its expected squared norm is
at most $\Pr[\Bin(j,p)\le p(i+j)/2]$. Since multiplication by $g(S,\cdot)$
is a contraction, \eqref{eq:band} follows from Bernstein's inequality
and the Cauchy--Schwarz inequality.

The case $m=0$ is immediate. For $m\ge1$, choose a positive integer
$l\ge4r/p$ and set $\phi_0=1$ and
$\phi_i=\lo{il}(f\phi_{i-1})$ for $1\le i\le m$. Both multiplication by
$f$ and orthogonal projection are contractions, so $\norm{\phi_i}_2\le1$.
Applying~\eqref{eq:band} at levels $(i-1)l$ and $il$ gives
\[
  \norm{f^i-\phi_i}_2
  \le\norm{f^{i-1}-\phi_{i-1}}_2+2e^{-c_0pl/m}
  \le 2i e^{-c_0pl/m}.
\]
Choose $l$ large enough that
$2m(1+\sum_i\abs{\beta_i})e^{-c_0pl/m}\le2^{-8cK}$.
Such an $l$ is polynomial in the stated parameters. The polynomial
$\sum_i\beta_i\phi_i$ of degree at most $ml$ then approximates $B(f)$
in $L^2$ to within $2^{-8cK}$. The orthogonal projection
$\lo{ml}B(f)$ does at least as well. Apply Lemma~\ref{lem:lpraise} to $B(f)$.
\end{proof}

In Lemmas~\ref{lem:avg} and~\ref{lem:comp}, if the target is real we
can take the real part of the approximating polynomial. For matrices
of dimension $D\le2^w$, we apply Lemma~\ref{lem:avg} entrywise with
precision $K+w$. Minkowski's inequality in $L^{c/2}$ bounds the error in
$\norm{\cdot}_{c,\hs}$ by $D2^{-K-w}\le2^{-K}$.

\subsection{Pointwise certificates}

Suppose the answer at $v$ is forced to be $1-\sigma$ at $x$. On every
good face containing $x$ we then have $z_v=1-\sigma$. Thus
$h=eg\one_{\{z_v=\sigma\}}$ satisfies $\Av h(x)=0$ for any factor $g$.
An $L^8$ approximation $P$ to $\Av h$ need not vanish at $x$. The next
lemma bounds $\abs{P(x)}^2$ at all such points by a single sum of
squares of small $L^4$ norm. The factor $g$ lets us focus on the faces
on which a given child is specified.

\begin{lemma}\label{lem:wrong}\resultmark{Lemma}
Fix a node $v$, a label $\sigma\in\{0,1\}$, and an integer $K\ge1$.
Suppose $g$ has degree at most $r$ on faces and $\abs g\le1$. Set
$h=eg\one_{\{z_v=\sigma\}}$, and let $P$ be a polynomial with
$\norm{P-\Av h}_8\le2^{-K-4}$. There is a sum of squares $E$ with
$\norm E_4\le2^{-K}$ such that $\abs{P(x)}^2\le E(x)$ whenever the answer
at $v$ is forced to be $1-\sigma$ at $x$. For fixed $H$, the order of $E$
is polynomial in $\deg P$, $r$, $q$, $K$, $T+1$, $w+1$, $\log(2M)$, $1/p$,
and $1/\Delta$.
\end{lemma}

\begin{proof}
It suffices to find one polynomial $P_0$ with
$\norm{P_0-\Av h}_8\le2^{-K-5}$ and a sum of squares $E_0$ with
$\norm{E_0}_4\le2^{-K-2}$ and $\abs{P_0}^2\le E_0$ wherever the answer
at $v$ is forced to be $1-\sigma$. Indeed, $\norm{P-P_0}_8\le2^{-K-3}$,
so $E=2E_0+2\abs{P-P_0}^2$ has the required properties. Here and below we
use that the squared modulus of a complex polynomial is the sum of the
squares of its real and imaginary parts. We argue by induction on the
height of $v$.

Let $v$ be a leaf. If it is complemented, we replace $(a,b,\sigma)$ by
$(1-b,1-a,1-\sigma)$ and work with $\lmax(A_v)$. Thus we may assume that
$v$ is plain. Write $A=A_v(x)$, let $D\le2^w$ be its dimension, and put
$\nu=2^{-10(K+w+\lceil\log(2/\Delta)\rceil+10)}$.

Suppose first that $\sigma=0$. Let $B_x=B(A)$ for the filter of
Lemma~\ref{lem:filter} with $\theta_0=a-\Delta/3$ and $\theta_1=a$, and
let $P_0$ be a polynomial with $\norm{P_0-\Av h}_8\le\nu$, given by
Lemma~\ref{lem:avg}. If $h(S,x)\ne0$ for some $S$, then $x$ lies on a
$0$-leaf of the tree of $v$, so $\lmax(A)<a-\Delta/3$ and
$\norm{B_x}_\op\le\nu$. Since $B_x$ does not depend on $S$, it follows
that $\norm{B_x\Av h(x)}_\hs\le\sqrt D\,\nu$ for all $x$, and therefore
$\norm{B_xP_0}_{8,\hs}\le2\sqrt D\,\nu$. If the answer at $v$ is forced
to be $1$, then $\norm{B_x}_\op\ge1/2$. We may therefore take
$E_0=4\norm{B_xP_0}_\hs^2$, for which $\norm{E_0}_4\le16D\nu^2$.

Suppose next that $\sigma=1$. Use the filter $B_x=B(A)$ with
$\theta_0=b$ and $\theta_1=b+\Delta/6$. Let $\rho=\rho(S,x)$ be the
state on the accepting leaf reached by $x$, extended by zero on
rejecting leaves and bad faces. Set $\gamma=\Tr(B_x\rho)$. On the
support of $h$ we have $\Tr(A\rho)>b+\Delta/3$. Since $A\preceq I$,
the spectral measure of $\rho$ with respect to $A$ gives weight
greater than $\Delta/6$ to $[b+\Delta/6,1]$, so $\gamma\ge\Delta/12$.

We want a matrix $G$ for which $\Tr(B_xG)$ approximates $h$. The
choice $h\rho/\gamma$ is exact on the support of $h$, but the reciprocal
may have high degree on faces. Instead set
$m=\lceil(12/\Delta)\ln(1/\nu)\rceil$ and define on all faces
\[
  G=h\rho\sum_{j=0}^{m-1}(1-\gamma)^j.
\]
Then $\Tr(B_xG)=h(1-(1-\gamma)^m)$, so
\begin{equation}\label{eq:normal}
  \abs{\Tr(B_xG)-h}\le(1-\Delta/12)^m\le\nu
  \qquad\text{and}\qquad
  \norm G_\hs\le m.
\end{equation}
If the entries of $B_x$ have degree $l$, the entries of $G$ have degree
at most $r+2q+m(l+q)$ on faces. By Lemma~\ref{lem:avg}, applied entrywise
to $G/m$, there is a matrix-valued polynomial $\widetilde G$ with
$\norm{\widetilde G-\Av G}_{8,\hs}\le\nu/\sqrt D$. Let $P_0$ be as before
and $Q_0=\Tr(B_x\widetilde G)$. Since $B_x$ does not depend on $S$,
\eqref{eq:normal} gives $\abs{\Tr(B_x\Av G)-\Av h}\le\nu$, and since
$\norm{B_x}_\hs\le\sqrt D$ we obtain
\[
  \norm{Q_0-P_0}_8\le3\nu,\qquad\norm{\widetilde G}_{8,\hs}\le m+1.
\]
If the answer at $v$ is forced to be $0$, then
$\norm{B_x}_\hs\le\sqrt D\,\nu$, so
$\abs{Q_0}\le\sqrt D\,\nu\norm{\widetilde G}_\hs$. We may therefore take
\[
  E_0=2\abs{P_0-Q_0}^2+2D\nu^2\norm{\widetilde G}_\hs^2,
\]
for which $\norm{E_0}_4\le18\nu^2+2D\nu^2(m+1)^2$. In both cases
$\norm{E_0}_4\le2^{-K-2}$ by the choice of $\nu$.

Now let $v$ be a $\max$ node and put $K'=K+2\lceil\log(2M)\rceil+10$.
In each case below, use Lemma~\ref{lem:avg} to approximate the
indicated averages to within $2^{-K'-5}$ in $L^8$. Apply the induction
hypothesis at the children with precision $K'$.

Suppose first that $\sigma=0$. On a good face, label $0$ at $v$ implies
label $0$ at every child $u$, so
$h=eg_u\one_{\{z_u=0\}}$ with $g_u=g\one_{\{z_v=0\}}$. Choose one polynomial $P_0$
approximating $\Av h$ and use it at every child with the factor $g_u$. If the answer at $v$ is forced to be $1$, then
the answer at some child is forced to be $1$, so $E_0=\sum_uE_u$
dominates $\abs{P_0}^2$.

Suppose next that $\sigma=1$. Write $h=\sum_uh_u$, where $h_u$ is the
restriction of $h$ to the pairs $(S,x)$ for which the tree at $v$
specifies child $u$. The indicator $I_u$ of this event has degree less
than $q$ on faces and implies $z_u=1$ on good faces. Hence
$h_u=e(gI_u)\one_{\{z_u=1\}}$. Approximate $\Av h_u$ by $P_u$, apply
the induction hypothesis at $u$, and put $P_0=\sum_u P_u$. If the answer at $v$ is forced to be $0$,
then so is the answer at every child, and $E_0=M\sum_uE_u$ dominates
$\abs{P_0}^2$ by the Cauchy--Schwarz inequality.

In both cases $\norm{P_0-\Av h}_8\le M2^{-K'-5}\le2^{-K-5}$ and
$\norm{E_0}_4\le M^2\,2^{-K'}\le2^{-K-2}$. A $\min$ node is treated in the
same way with the roles of $0$ and $1$ interchanged. At each level, the
degree of the factor $g$ grows by at most $2q$ and the precision grows
by $O(\log(2M))$, so for fixed $H$ all orders are polynomial in the
stated parameters.
\end{proof}

\subsection{Proof of Theorem~\ref{th:sos}}\label{sec:sosproof}

Let
\[
  K=100(k+10),\qquad\eta=2^{-K},\qquad q=\lceil16(K+\log(2M)+10)\rceil,
\]
and let $p$ be as in Lemma~\ref{lem:labels}. At the root $v$ let
$\Phi_\sigma=\Av(e\one_{\{z_v=\sigma\}})$ for $\sigma\in\{0,1\}$. Then
$1-\Phi_0-\Phi_1=\Av(1-e)$ takes values in $[0,1]$ and has uniform mean at
most $M2^{-q}$. By Lemma~\ref{lem:avg} there is a real polynomial $P$
with $\norm{P-\Phi_1}_{16}\le\eta/64$, and then
\[
  \norm{(1-P)-\Phi_0}_8\le\eta/64+(M2^{-q})^{1/8}\le\eta/16.
\]
Lemma~\ref{lem:wrong} with $g=1$, applied to $1-P$ with $\sigma=0$ and to
$P$ with $\sigma=1$, gives sums of squares $E_0,E_1$ with
$\norm{E_0}_4,\norm{E_1}_4\le\eta$ such that
\[
  (1-P)^2\le E_0\ \text{on }Y\qquad\text{and}\qquad P^2\le E_1\ \text{on }Z.
\]

The natural candidates for $f_+$ and $f_-$ are $P^2$ and $1-(1-P)^2$,
but these are in the wrong order wherever $0<P<1$. We correct this by
normalizing the vector $(\Phi_1,1-\Phi_1)$ before squaring. Let
$\psi(s)=(s^2+(1-s)^2)^{-1/2}$ for $s\in[0,1]$. Since
$s^2+(1-s)^2=1-2s(1-s)$ with $2s(1-s)\in[0,1/2]$, and the Taylor
coefficients of $(1-\zeta)^{-1/2}$ lie in $[0,1]$, truncating this series
after $K+4$ terms gives a polynomial in $s$ within $\eta/2$ of $\psi$ on
$[0,1]$, with absolute coefficient sum $2^{O(K)}$. Apply
Lemma~\ref{lem:comp} with $c=16$ and precision $K+2$ to half of this
polynomial, which is bounded by one on $[0,1]$. Doubling the resulting
real approximant gives a polynomial $W$ with
$\norm{W-\psi(\Phi_1)}_{16}\le\eta$.

Let $u_1=WP$ and $u_0=W(1-P)$. By H\"older's inequality, $u_1$ and $u_0$
are within $5\eta$ in $L^8$ of $\Phi_1\psi(\Phi_1)$ and
$(1-\Phi_1)\psi(\Phi_1)$, whose squares sum to one. Hence
$\delta=u_0^2+u_1^2-1$ satisfies $\norm\delta_4\le30\eta$, and moreover
$\norm{W^2(E_0+E_1)}_2\le18\eta$. Let $\alpha=2^{-k-8}$ and
\[
  \Omega=\alpha+\frac{\delta^2}{\alpha}+W^2(E_0+E_1),\qquad
  f_+=u_1^2+\Omega,\qquad f_-=1-u_0^2-\Omega.
\]
Clearly $f_+$ and $1-f_-$ are sums of squares, and so is
\[
  f_+-f_-=\delta+2\Omega
  =\frac2\alpha\Bigl(\delta+\frac\alpha4\Bigr)^2+\frac{15\alpha}8
   +2W^2(E_0+E_1).
\]
Its $L^2$ norm is at most $2\alpha+66\eta+1800\eta^2/\alpha<2^{-k}$.

On $Y$ we have $u_0^2\le W^2E_0$, and since $\alpha+\delta^2/\alpha\ge
2\abs\delta$,
\[
  f_+=1+\delta-u_0^2+\Omega\ge1+\delta+\alpha+\frac{\delta^2}\alpha\ge1.
\]
Similarly $u_1^2\le W^2E_1$ on $Z$, and hence $f_-=u_1^2-\delta-\Omega\le0$
there. Since $f_+\ge0$, $f_-\le1$, and $f_-\le f_+$ everywhere, each
interval $[f_-(x),f_+(x)]$ meets $[0,1]$, and the intersection contains
$1$ if $x\in Y$ and $0$ if $x\in Z$. Choose $f(x)$ accordingly.
The order bound follows from the preceding lemmas because $q$ and
$1/p$ are polynomial in the stated parameters for fixed $H$.
\qed

\section{From random oracles to public coins}\label{sec:oracle}

\subsection{Uniform verifiers}\label{sec:public}

Arthur's public message will be the seed of a $t$-wise uniform oracle
table, and he must be able to answer queries to this table efficiently
and coherently.

\begin{lemma}\label{lem:kwise}\resultmark{Lemma}
For all integers $\ell,t\ge1$, one can construct in time $\poly(\ell,t)$
a reversible circuit of size $\poly(\ell,t)$ implementing
\[
  \lvert\mathbf c,u,b\rangle\longmapsto
  \lvert\mathbf c,u,b\oplus x_u(\mathbf c)\rangle .
\]
Here the seed $\mathbf c$ has at most $2(\ell+1)t$ bits, the address
$u$ ranges over $\{0,1\}^{\le\ell}$, and the table $(x_u(\mathbf c))_u$
is $t$-wise uniform for a uniformly random seed.
\end{lemma}

\begin{proof}
Let $\kappa$ be the least power of two with $\kappa\ge\ell+1$. We
construct $\mathbb K=\F_{2^\kappa}$ as a tower of quadratic extensions.
Let $\mathbb K_0=\F_2$ and $\theta_0=1$. Given $\mathbb K_i$ and an
element $\theta_i$ of absolute trace one, let
$\mathbb K_{i+1}=\mathbb K_i[z]/(z^2+z+\theta_i)$ and $\theta_{i+1}=z\theta_i$.
The polynomial $z^2+z+\theta_i$ is irreducible because elements of the
form $u^2+u$ have absolute trace zero, and $\theta_{i+1}$ again has
absolute trace one because its relative trace is $\theta_i$. A
multiplication in $\mathbb K_{i+1}$ takes a constant number of operations
in $\mathbb K_i$, so arithmetic in $\mathbb K=\mathbb K_{\log\kappa}$ has
cost polynomial in $\kappa$.

Map each address $u$ to the element $z_u\in\mathbb K$ whose coordinate
vector in the tower basis is $1u$, padded with zeros on the left. This
map is injective. The seed consists of $c_0,\ldots,c_{t-1}\in\mathbb K$,
and $x_u(\mathbf c)$ is the first coordinate of $\sum_{j<t}c_j z_u^j$.
For any $r\le t$ distinct points, Lagrange interpolation makes the
evaluation map onto $\mathbb K^r$ surjective. Since it is linear, uniform
coefficients give independent uniform values, and hence independent
uniform first coordinates. Compute the bit reversibly, XOR it into the
target register, and uncompute the workspace.
\end{proof}

\begin{theorem}\label{th:prefix}\resultmark{Theorem}
For every word $\omega$, $\Ac{\Class_\omega}=\Pub{\Class_\omega}$.
Moreover, every promise problem in $\Class_\omega^O$ for a set of oracles
$O$ of positive measure belongs to $\Pub{\Class_\omega}$. Both statements
relativize.
\end{theorem}

Theorem~\ref{th:main} is the case of the empty word.

\begin{proof}
Suppose that $\Pi\in\Class_\omega^O$ for all $O$ in a set of positive
measure. Since there are countably many polynomial-time verifiers, and
for each of them the event that it is correct on all promised inputs is
a countable intersection of events depending on finitely many oracle
bits, a single verifier is correct on an event $\mathcal E$ of positive
probability. By L\'evy's zero--one law, the conditional probability of
$\mathcal E$ given the first $n$ oracle bits tends to $\one_{\mathcal E}$
almost surely. We fix finitely many oracle bits on which the conditional
probability is at least $0.99$ and hardwire them into the verifier. The
remaining bits are still independent and uniform. For a promised input
$y$, let $V_y(x)$ be the value of the verifier as a function of the
remaining bits $x$ that it can access. Since $\mathcal E$ concerns all
inputs at once,
\[
  \E_UV_y\ge0.99\cdot\tfrac23\ \ \text{for}\ y\in\Pi_\yes,\qquad
  \E_UV_y\le0.99\cdot\tfrac13+0.01\ \ \text{for}\ y\in\Pi_\no.
\]
The height is $\abs\omega$, and $T,w,\log M$ are polynomially bounded in
$n=\abs y$. By Corollary~\ref{cor:mean} a single polynomial bound $t(n)$
therefore suffices for all inputs of length $n$ to keep the change in
these expectations below $0.01$ under $t(n)$-wise uniformity.

Arthur sends a uniform seed as in Lemma~\ref{lem:kwise}, with $\ell$
a polynomial bound on the address length. He retains the hardwired bits
and answers all other queries coherently from the seeded table. The
marginal on these other addresses is still $t(n)$-wise uniform. For a
fixed seed, the payoff of every transcript and proof depends on the
seed only through the table $x$, so the value is exactly $V_y(x)$.
Averaging gives a value of at least $0.65$ on yes-instances and at most
$0.35$ on no-instances. Lemma~\ref{lem:majority} restores completeness
$2/3$ and soundness $1/3$.

Conversely, suppose that $\Pi\in\Pub{\Class_\omega}$. On inputs $y$ of
length $n$, the oracle verifier reads $m=C(n+1)$ public strings from
oracle addresses determined by $y$, the index of the copy, and the bit
position, and runs $m$ copies of the protocol in parallel as in
Lemma~\ref{lem:majority}. For a random oracle these strings are
independent and uniform. Fix a promised input and let $\bar p$ be the
average of the $m$ protocol values for these strings. For a sufficiently
large integer $C$, Hoeffding's inequality gives $\bar p\ge7/12$ on a
yes-instance and $\bar p\le5/12$ on a no-instance, except with
probability at most $2^{-3n-3}$. In either case, a second
application of Hoeffding's inequality to the independent Bernoulli
variables defining $\Maj_m$ gives completeness $2/3$ and soundness $1/3$.
By the union bound over the at most $2^n$ inputs of length $n$ and the Borel--Cantelli
lemma, almost surely only finitely many input lengths are exceptional,
and their answers can be hardwired.

All steps remain valid in the presence of an additional fixed oracle,
since it provides operations that do not depend on the random table.
\end{proof}

\subsection{Nonuniform verifiers}\label{sec:advice}

A verifier for $\Class_\omega/\mathsf{poly}$ receives a classical
advice string of polynomial length in addition to its input $y$. A
verifier for $\bqpadv$ receives a quantum advice state on polynomially
many qubits and no proof. We allow mixed advice states, which can be
purified by adding an unused register. In both models the advice may
depend on the input length and the oracle $O$, but must work for all
promised inputs of that length. For a fixed verifier $\mathcal V$ and
promise problem $\Pi$, let $\mathcal G_n$ be the event that some advice
makes $\mathcal V$ correct on every promised input of length $n$.

\begin{theorem}\label{th:advice}\resultmark{Theorem}
Let $\Pi$ be a promise problem and $\mathcal V$ a verifier for
$\Class_\omega/\mathsf{poly}$ or for $\bqpadv$. If
$\Pr[\mathcal G_n]\ge2^{-s(n)}$ for a polynomial $s$ and all sufficiently
large $n$, then $\Pi$ belongs to $\Class_\omega/\mathsf{poly}$ or to
$\bqpadv$, respectively.
\end{theorem}

\begin{corollary}\label{cor:advice}\resultmark{Corollary}
$\Ac{\qmaadv}=\qmaadv$ and $\Ac{\bqpadv}=\bqpadv$.
\end{corollary}

\begin{proof}
If $\Pi$ belongs to one of these classes relative to a set of oracles of
positive measure, then by countability a single verifier $\mathcal V$
works for a set of oracles of some positive measure $\mu$, and
$\Pr[\mathcal G_n]\ge\mu$ for all $n$. Theorem~\ref{th:advice} applies.
The reverse inclusions follow by ignoring the oracle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:advice}]
Fix a sufficiently large length $n$ with at least one promised input.
Let $y$ range over the promised inputs of length $n$, and let $x$ be
the part of the oracle accessible at this length. Let $v(x)$ be the
maximum over advice of the minimum success probability over $y$. Thus
$\mathcal G_n=\{x:v(x)\ge2/3\}$. We construct a game of value $R$ with
\[
  v(x)\le R(x)\le v(x)+1/48.
\]
The first inequality transfers the probability of good advice to the
game. The second lets us recover advice after selecting a seed.

For $\Class_\omega/\mathsf{poly}$, let $v_{\alpha,y}(x)$ be the value of
$\mathcal V$ on input $y$ with advice $\alpha$, and let
\[
  R(x)=v(x)=\max_\alpha\min_y r_{\alpha,y}(x),
\]
where $r_{\alpha,y}=v_{\alpha,y}$ for $y\in\Pi_\yes$ and
$r_{\alpha,y}=1-v_{\alpha,y}$ for $y\in\Pi_\no$. Since complementing the
value of a game amounts to interchanging $\max$ and $\min$ and
complementing the leaves, $R$ is the value of a game of height
$\abs\omega+2$ with $\log M=\poly(n)$. The game uses the correct answers
on the promised inputs only to establish the existence of a seed.
The final verifier has no access to these answers.

For $\bqpadv$, let $\Gamma_y(x)$ be the effect on the $h$-qubit advice
register corresponding to a correct answer on input $y$. The minimax
theorem gives
\begin{equation}\label{eq:minimax}
  v(x)=\max_\rho\min_y\Tr(\rho\,\Gamma_y(x))
  =\min_\pi\lmax\bigl(\E_{y\sim\pi}\Gamma_y(x)\bigr),
\end{equation}
where $\pi$ ranges over distributions on the promised inputs and
$\rho$ over density matrices. Let $R(x)$ be the minimum on the right
when $\pi$ ranges only over empirical distributions of lists of
$m=C(h+1)^2$ inputs, allowing repetitions. Here $C$ is a positive
integer. Restricting the minimum gives $R(x)\ge v(x)$.

For the upper bound, take independent samples $y_1,\ldots,y_m$ from
a minimizing distribution $\pi$ in~\eqref{eq:minimax}. Put
$G_i=\Gamma_{y_i}(x)-\E_{y\sim\pi}\Gamma_y(x)$ and
$\overline G=m^{-1}\sum_i G_i$. The $G_i$ are independent
centered Hermitian contractions, and for $j=h+1$,
\[
  \E\norm{\overline G}_\op^{2j}
  \le \E\Tr\bigl[(\overline G)^{2j}\bigr]\le2^h(2j)^{2j}m^{-j}.
\]
In the expansion of the trace, any term in which an index occurs only
once has expectation zero. The remaining terms involve at most $j$
distinct indices. There are at most $(2j)^{2j}m^j$ such terms before
normalization, and each has absolute trace at most $2^h$. Thus some
list satisfies
\[
  \norm{\overline G}_\op\le 2^{h/(2j)}\,2j/\sqrt m\le1/48
\]
for a sufficiently large absolute constant $C$. The largest eigenvalue
changes by at most this norm, proving $R(x)\le v(x)+1/48$. For each
list, the average effect is realized by choosing a uniform position
and testing the answer on that input. Minimizing over at most $2^{nm}$
lists gives a game of height one with $\log M=\poly(n)$.

In both cases $\Pr_U[R\ge2/3]\ge\Pr[\mathcal G_n]\ge2^{-s(n)}$. Apply
Theorem~\ref{th:games} with $P=U$, $a=2/3$, $b=5/8$,
$k=\lceil s(n)\rceil+1$, and $Q$ the distribution of the tables of
Lemma~\ref{lem:kwise} with the resulting $t=\poly(n)$. Since
$\Pr_Q[R>5/8]\ge2^{-s(n)}-2^{-k}>0$, some seed gives $R>5/8$.
Fix such a seed and use its table $x$ to simulate the oracle.
For $\Class_\omega/\mathsf{poly}$, the new advice consists of
this seed and an advice string $\alpha$ attaining the maximum in $R$.
The resulting verifier has value greater than $5/8$ on yes-instances
and less than $3/8$ on no-instances. For $\bqpadv$, use the seed in the
computational basis and a state attaining the maximum
in~\eqref{eq:minimax}. Its success probability on every promised input
is at least $v(x)>5/8-1/48$. A constant number of repetitions restores
the required gap in both cases. For $\bqpadv$ we supply independent
copies of the advice state. Lengths with no promised inputs impose no
conditions, and the finitely many exceptional lengths can be hardwired.
\end{proof}

\appendix
\section{Approximation in higher norms}\label{sec:noise}

Lemma~\ref{lem:avg} requires an approximation in $L^c$ given only a bound
on the Fourier tail in $L^2$. We replace the sharp Fourier truncation by a
combination of noise operators with complex parameters. This requires
contractivity of complex noise operators on $L^{2c}$ in a small region,
for which we include a direct proof. For the sharp region see Ivanisvili
and Nazarov~\cite{IN} and the references therein.

\begin{lemma}\label{lem:lpraise}\resultmark{Lemma}
Let $c\ge2$, $k\ge1$, and $d\ge0$ be integers, and let $f$ be a complex
function on $\cube$ with $\norm f_{2c}\le1$ and
$\norm{\hi df}_2\le2^{-8ck}$. There is a polynomial $R$ of degree
$\poly_c(d+1,k)$, independent of $N$, with $\norm{R-f}_c\le2^{-k}$. If $f$
is real, $R$ can be taken real.
\end{lemma}

\begin{proof}
For complex $\theta$ let $T_\theta$ be the operator with
$T_\theta\chi_J=\theta^{\abs J}\chi_J$. Let $m=32c$, and let
$\phi(z)=1-(1-z)^{1/m}$ for $\abs z<1$, with the principal branch. We first
show that $T_{\phi(z)}$ is a contraction on $L^{2c}$. For $\theta=\phi(z)$
we have $\abs{1-\theta}\le2^{1/m}$ and $\abs{\arg(1-\theta)}\le\pi/(2m)$,
and an elementary computation gives
\[
  1-\abs\theta^2\ge0.9\abs{1-\theta}\qquad\text{and}\qquad
  \abs{\operatorname{Im}\theta}\le\frac{1-\abs\theta^2}{8c}.
\]
Let $a,b\in\mathbb C$, put $A_\theta=\abs a^2+\abs{\theta b}^2$ and
$B_\theta=2\operatorname{Re}(\bar a\theta b)$, and let $x$ be a uniformly
random sign. Then $\abs{a+x\theta b}^2=A_\theta+xB_\theta$, so
\[
  \E_x\abs{a+x\theta b}^{2c}=\mathcal Q(A_\theta,B_\theta^2),
  \qquad\text{where}\quad
  \mathcal Q(A,\tau)=\sum_{j=0}^{\lfloor c/2\rfloor}\binom c{2j}A^{c-2j}\tau^j.
\]
Comparing coefficients gives
$2A\,\partial_\tau\mathcal Q\le(c-1)\,\partial_A\mathcal Q$ for
$A,\tau\ge0$. In $2A\,\partial_\tau\mathcal Q$ and
$\partial_A\mathcal Q$, the ratio of the coefficients of
$A^{c-2j+1}\tau^{j-1}$ is $(c-2j+1)/(2j-1)$ for
$1\le j\le\lfloor c/2\rfloor$. Moreover
$A_1-A_\theta=(1-\abs\theta^2)\abs b^2$ and, by expanding the real part,
\[
  B_\theta^2-B_1^2\le12\abs{\operatorname{Im}\theta}\abs{ab}^2
  \le\frac3{2c}(1-\abs\theta^2)\abs{ab}^2.
\]
If $a=0$ the contraction is clear. Otherwise $A\ge\abs a^2$ and
$\tau\ge0$ on the segment from $(A_1,B_1^2)$ to $(A_\theta,B_\theta^2)$,
and along this segment the derivative of $\mathcal Q$ is at most
\[
  -(A_1-A_\theta)\,\partial_A\mathcal Q
  +\frac{c-1}{2\abs a^2}\cdot\frac3{2c}(1-\abs\theta^2)\abs{ab}^2\,
   \partial_A\mathcal Q
  \le-\frac14(A_1-A_\theta)\,\partial_A\mathcal Q\le0.
\]
Hence $\E_x\abs{a+x\theta b}^{2c}\le\E_x\abs{a+xb}^{2c}$, and applying
this inequality one coordinate at a time proves that $T_\theta$ is a
contraction on $L^{2c}$.

The map $z\mapsto T_{\phi(z)}f$ is analytic on the unit disc with values
of norm at most one in $L^{2c}$, so its Taylor coefficients
$f_0,f_1,\ldots$ satisfy $\norm{f_i}_{2c}\le1$ by Cauchy's estimate. As
$\phi(0)=0$, the coefficient $f_i$ has degree at most $i$. Let
$\eta=2^{-8c}/(d+1)$. For $0\le\lambda\le1-\eta$, the series evaluated at
$z=1-(1-\lambda)^m\le1-\eta^m$ equals $T_\lambda f$, and its truncation at
degree
\[
  n=\bigl\lceil\eta^{-m}\bigl((8c+1)k\ln2+m\ln(1/\eta)\bigr)\bigr\rceil
\]
approximates $T_\lambda f$ in $L^{2c}$ to within
$\eta^{-m}e^{-n\eta^m}\le2^{-(8c+1)k}$.

Let $\mathcal S=I-(I-T_{1-\eta})^k$. The multiplier of $I-\mathcal S$ on
$\chi_J$ is $(1-(1-\eta)^{\abs J})^k$, which is at most
$(d\eta)^k\le2^{-8ck}$ for $\abs J\le d$ and at most one otherwise, so
$\norm{(I-\mathcal S)f}_2\le2^{1-8ck}$. Since $T_s T_t=T_{st}$, we can
expand $\mathcal S$ as a linear combination of $T_{(1-\eta)^j}$,
$1\le j\le k$, with coefficients of total absolute value less than
$2^k$. Replacing each $T_{(1-\eta)^j}f$ by the corresponding Taylor
approximation gives a polynomial $R$ of degree at most $n$ with
$\norm{R-\mathcal S f}_{2c}\le2^{-8ck}$. Therefore
\[
  \norm{R-f}_2\le3\cdot2^{-8ck}\qquad\text{and}\qquad
  \norm{R-f}_{2c}\le2^{k+1},
\]
and H\"older's inequality,
$\norm{g}_c\le\norm g_2^{1/(c-1)}\norm g_{2c}^{(c-2)/(c-1)}$, gives
$\norm{R-f}_c\le2^{-k}$. If $f$ is real, all Taylor coefficients are
real, since $\phi$ has real Taylor coefficients.
\end{proof}

\pdfbookmark[1]{Acknowledgments}{acknowledgments}
\section*{Acknowledgments}
We thank Zhengfeng Ji for fruitful discussions.

\par\smallskip\noindent\textbf{Use of generative AI.}\enspace
We used OpenAI's GPT-6.3~Astra to survey and synthesize the relevant
literature and to explore possible proof strategies. It also helped us
draft the paper and present our results clearly.

\clearpage
\pdfbookmark[1]{References}{bibliography}
\begingroup
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{2.5pt plus 1pt minus .5pt}

\endgroup
\end{document}